\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.7cm]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Primitive solutions of $m\,d(m)=n\,d(n)$]{Primitive solutions of $m\,d(m)=n\,d(n)$ and symmetric primes}
\author{Vamshi Jandhyala}
\date{24 December 2026. Preprint v1; not peer reviewed}

\begin{document}

\begin{abstract}
Let $d(n)$ be the number of divisors of $n$. Guy asked, in problem B12 of \emph{Unsolved Problems in Number Theory}, whether the equation $m\,d(m)=n\,d(n)$ has infinitely many primitive solutions; Noppakaew and Pongsriiam also proposed studying its primitive solutions in 2023. We show that for primes $p<q$ a solution with $m/n=p/q$ exists exactly when $q-p$ divides $p-1$, which for primes is the condition that $\{p,q\}$ be a symmetric pair in the sense of Fletcher, Lindgren and Pomerance, or $\{2,3\}$. Every such solution is a multiple of $m=p^xq^{qx-1}$, $n=p^{x-1}q^{qx}$, where $x=(p-1)/(q-p)$, and this pair is primitive. Banks, Pollack and Pomerance proved that there are infinitely many symmetric pairs, so there are infinitely many primitive solutions, under Guy's definition and under the finer one of OEIS A338385. The reduction is formalised in Lean, with the theorem of Banks, Pollack and Pomerance as a stated hypothesis.
\end{abstract}

\maketitle

\section{Introduction}

Write $d(n)$ for the number of positive divisors of $n$. The map $n\mapsto n\,d(n)$ is not injective: $18\,d(18)=27\,d(27)=108$, and similarly $24\,d(24)=32\,d(32)$, $56\,d(56)=64\,d(64)$ and $192\,d(192)=224\,d(224)$. Since $d$ is multiplicative, each solution produces infinitely many more: if $m\,d(m)=n\,d(n)$ and $c$ is coprime to $mn$, then $(cm,cn)$ is again a solution. Guy therefore asked for primitive solutions, as Moser had for $m\sigma(m)=n\sigma(n)$ in problem B11 \cite[B11, B12]{guy}. Guy records a family of primitive solutions of the form $(2^ap,2^bq)$ with $p$ and $q$ prime, and remarks that ``it does not immediately follow that these are infinitely numerous''. Bernard Schott's OEIS entries A338382, A338384 and A338385 (2020) list the values and the primitive pairs, A338384 asks the question with Guy's definition of primitive and states that the answer ``seems not to be known'' \cite{oeis}. Noppakaew and Pongsriiam \cite[Example~9]{np} propose the primitive solutions of $x\,d(x)=y\,d(y)$ as a problem ``to the interested reader''.

There are two readings of ``primitive''.

\begin{definition}
A solution of $m\,d(m)=n\,d(n)$ is a pair of positive integers $m<n$ with $m\,d(m)=n\,d(n)$. It is \emph{primitive in Guy's sense} if for no common divisor $g>1$ of $m$ and $n$ is $(m/g,n/g)$ a solution. It is \emph{primitive in Schott's sense} if there is no common divisor $g>1$ such that $(m/g,n/g)$ is a solution and $m\,d(m)=g\,d(g)\,(m/g)\,d(m/g)$.
\end{definition}

The second reading is the one implemented by David A. Corneth's program in A338384 and used for the list A338385. Guy's sense implies Schott's. The converse fails: for $(20000,25000)$ the only common divisor $g>1$ for which $(m/g,n/g)$ is a solution is $g=50$, giving $(400,500)$, and $d(20000)=30\ne90=d(50)\,d(400)$; so the pair is primitive in Schott's sense but not in Guy's. Up to $n=300{,}000$ there are $10{,}156$ solutions, of which $38$ are primitive in Guy's sense and $46$ in Schott's.

Following Fletcher, Lindgren and Pomerance \cite{flp}, a pair of distinct odd primes $\{p,q\}$ is \emph{symmetric} if $\gcd(p-1,q-1)=|p-q|$. For odd primes $p<q$ this is the same as $q-p\mid p-1$, since $\gcd(p-1,q-1)$ always divides $q-p$, and $q-p\mid p-1$ implies $q-p\mid q-1$. The only pair of primes $p<q$ with $q-p\mid p-1$ that contains $2$ is $\{2,3\}$.

\begin{theorem}\label{thm:main}
There are infinitely many primitive solutions of $m\,d(m)=n\,d(n)$, in Guy's sense and therefore in Schott's.
\end{theorem}

The proof has two parts. The new one is Proposition~\ref{prop:explicit}: a solution with $m/n=p/q$, for primes $p<q$, exists exactly when $\{p,q\}$ is symmetric or equal to $\{2,3\}$, and then there is a unique primitive one, $m=p^xq^{qx-1}$, $n=p^{x-1}q^{qx}$ with $x=(p-1)/(q-p)$. The two smallest primitive solutions of this kind are $(18,27)=(2\cdot3^2,3^3)$ and $(1875,3125)=(3\cdot5^4,5^5)$. The other part is the theorem of Banks, Pollack and Pomerance \cite[Lemma~2]{bpp}, which gives arbitrarily large sets of primes any two of which are symmetric, and in particular infinitely many symmetric pairs. Twin primes are symmetric, so the twin prime conjecture would already suffice; their proof avoids it by combining sets of Heath-Brown \cite{hb} with Maynard's theorem on prime values of linear forms \cite{maynard}.

\section{Ratios of two primes}

\begin{lemma}\label{lem:classify}
Let $p<q$ be primes and $x,y\ge1$ integers. Then $p(x+1)y=qx(y+1)$ if and only if $x(q-p)=p-1$ and $y=qx$.
\end{lemma}

\begin{proof}
Put $h=q-p\ge1$. Expanding, $p(x+1)y=qx(y+1)$ says $py=hxy+qx$, that is,
\[
(p-hx)\,y=qx .
\]
The right side is positive, so $r=p-hx$ satisfies $1\le r\le p-1$, and $x<p$ because $h\ge1$. Since $0<x<p$ and $p$ is prime, $\gcd(r,x)=\gcd(p-hx,x)=\gcd(p,x)=1$. Now $r$ divides $qx$ and is coprime to $x$, so $r$ divides $q$; as $r<p<q$ and $q$ is prime, $r=1$. Hence $hx=p-1$ and $y=qx$. Conversely, if $hx=p-1$ and $y=qx$ then $(p-hx)y=y=qx$, and the computation reverses.
\end{proof}

\begin{proposition}\label{prop:explicit}
Let $p<q$ be primes. A solution $(m',n')$ with $qm'=pn'$ exists if and only if $q-p\mid p-1$. In that case put $x=(p-1)/(q-p)$ and
\[
m=p^{x}q^{qx-1},\qquad n=p^{x-1}q^{qx}.
\]
The solutions with $qm'=pn'$ are exactly the pairs $(um,un)$ with $u$ coprime to $pq$. The pair $(m,n)$ is primitive in Guy's sense, and it is the only solution with $m/n=p/q$ that is primitive in either sense.
\end{proposition}

\begin{proof}
Let $(m',n')$ be any pair of positive integers with $qm'=pn'$. Then $p\mid m'$, and we can write $m'=p^{a}q^{b}u$ with $a\ge1$, $b\ge0$ and $u$ coprime to $pq$; then $n'=p^{a-1}q^{b+1}u$. By multiplicativity,
\[
d(m')=(a+1)(b+1)\,d(u),\qquad d(n')=a(b+2)\,d(u),
\]
and after cancelling $p^{a-1}q^{b}u\,d(u)$ the equation $m'd(m')=n'd(n')$ becomes $p(a+1)(b+1)=qa(b+2)$. By Lemma~\ref{lem:classify}, with $(x,y)$ replaced by $(a,b+1)$, this holds exactly when $a(q-p)=p-1$ and $b+1=qa$. So a solution of ratio $p/q$ forces $q-p\mid p-1$, and then $a=x$, $b=qx-1$ and $(m',n')=(um,un)$; conversely each such pair is a solution, and $u=1$ gives $(m,n)$.

If $g>1$ divides $m$ and $n$ and $(m/g,n/g)$ were a solution, it would have ratio $p/q$, so $m\mid m/g$, which is impossible. Hence $(m,n)$ is primitive in Guy's sense, and so in Schott's. Finally, a solution $(um,un)$ with $u>1$ is not primitive in Schott's sense: $g=u$ divides both, $(m,n)$ is a solution, and since $u$ is coprime to $m$, $um\,d(um)=u\,d(u)\,m\,d(m)$.
\end{proof}

For $(p,q)=(2,3)$ and $(3,5)$, $x=1$ and the proposition gives $(18,27)$ and $(1875,3125)$. For $(p,q)=(5,7)$, $x=2$ and the pair is $(5^2\cdot7^{13},\,5\cdot7^{14})$. Solutions whose reduced ratio is not a quotient of two primes also exist, such as $(24,32)$ with ratio $3/4$; we do not need them.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\begin{theorem}[Banks, Pollack and Pomerance {\cite[Lemma~2]{bpp}}]\label{thm:bpp}
For every $k\ge2$ there is a set of $k$ primes, all greater than $k$, any two of which form a symmetric pair.
\end{theorem}

Their proof takes a set $A$ of $k'$ positive integers with $\gcd(a,b)=b-a$ for all $a<b$ in $A$, which exists for every $k'$ by Heath-Brown \cite{hb}, and applies Maynard's theorem \cite[Theorem~3.4]{maynard} to the admissible set of forms $at+1$, $a\in A$: for suitable $k'$, infinitely many $t$ make at least $k$ of them prime. If $at+1$ and $bt+1$ are both prime, their difference $(b-a)t$ divides $at$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Given $N\ge2$, Theorem~\ref{thm:bpp} with $k=N$ gives a symmetric pair of primes $p<q$ with $p>N$. Then $q-p\mid p-1$, and Proposition~\ref{prop:explicit} gives a primitive solution $(m,n)$ with $m\ge p>N$. So the primitive solutions are unbounded, hence infinite in number.
\end{proof}

\begin{remark}
The ratios $p/q$ of these solutions are infinitely many distinct quotients of two primes. In the proof of Banks, Pollack and Pomerance the set $A$ is finite, so some pair $a<b$ in $A$ gives two primes $at+1$, $bt+1$ for infinitely many $t$, and then $x=a/(b-a)$ is the same for all of them. So some value of $x$ occurs infinitely often, although the proof does not say which. For $x=1$ the condition is $q=2p-1$, and infinitely many such prime pairs would follow from Dickson's prime $k$-tuples conjecture, but are not known.
\end{remark}

\section*{Formal verification}

Lemma~\ref{lem:classify} (in both directions) and Proposition~\ref{prop:explicit} are formalised in Lean~4 with Mathlib (\texttt{lean/LeanProofs/GuyB12/Main.lean}): the equivalence ``a solution of ratio $p/q$ exists if and only if $q-p\mid p-1$'' is \texttt{ratio\_exists\_iff}, the description of all solutions of ratio $p/q$ as $(um,un)$ is \texttt{sol\_shape} with its converse \texttt{mul\_sol}, primitivity in Guy's sense is \texttt{explicit\_primitive}, and uniqueness under Schott's reading is \texttt{unique\_primitive}. Theorem~\ref{thm:bpp} is not formalised: its consequence that there are symmetric pairs $p<q$ with $p$ arbitrarily large is the hypothesis \texttt{SymmetricPairsUnbounded}, and \texttt{infinite\_primP1\_of\_symmetric} and \texttt{infinite\_primP2\_of\_symmetric} derive Theorem~\ref{thm:main} from it. The file also deduces Theorem~\ref{thm:main} directly from Maynard's theorem, following the proof of Banks, Pollack and Pomerance with two primes: Heath-Brown's sets (\texttt{coeffSet\_prop}, built by the least-common-multiple induction of the standard solution of USAMO 1998, Problem~B2 \cite{scholes}) and the deduction from the hypothesis \texttt{MaynardTwo}, a statement of Maynard's theorem with two prime values (\texttt{infinite\_primP1}, \texttt{infinite\_primP2}). The file has no \texttt{sorry}; \texttt{lean/CheckClaims.lean} prints the axioms of thirteen named theorems, each of which uses only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Sixteen planted errors in the statements are each rejected by Lean. The program \texttt{verify/recheck.py} independently counts the solutions up to $n=300{,}000$, compares the first $20$ primitive pairs with OEIS A338385, checks Lemma~\ref{lem:classify} for all prime pairs $p<q\le3000$ and the primitivity in Proposition~\ref{prop:explicit} for all $q\le300$, and confirms the $(20000,25000)$ example.

\section*{Data availability and AI use}
Code and the Lean formalisation are in the folder \texttt{n-times-divisor-count} of \url{https://github.com/jvvk/mathematics} (tag \texttt{n-times-divisor-count-v1}), archived on Zenodo as \doi{10.5281/zenodo.25601387}. Prepared with AI assistance.

\end{document}